\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{highlight}{RGB}{10,85,97}
\newcommand{\runningtitle}{Tseitin refutations at critical carving width}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Tseitin Refutations and Recovery at Critical Carving Width},
  pdfkeywords={Tseitin formulas, carving width, polynomial calculus, parity constraints}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\cw}{\operatorname{cw}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cD}{\mathcal D}
\newcommand{\cW}{\mathcal W}
\newcommand{\rel}[1]{\mathrel{\sim_{#1}}}

\newcommand{\emp}{\varnothing}
\begin{document}
\title{Tseitin Refutations and Recovery\\[2pt]at Critical Carving Width}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
For an odd Tseitin system on a connected graph, delete one
vertex equation. The other equations force the opposite charge at that
vertex. We prove that recovering its complete parity table takes
exactly the reduced polynomial calculus degree of refuting the
original system, over every field of characteristic different
from two. One tree certifies all choices of the omitted vertex.
When the carving width is twice the degree bound $r$, we give an
exact cut test for attaining degree $r$ with complete tables.
Beyond checking the tree edges, a node of valency at least
five needs only cuts of two or three consecutive branches. We classify the simple
cubic graphs that admit degree-three refutations when they have at least fourteen vertices and
each cut of size below six has a shore of at most three vertices. The equality between refutation and recovery
depends on the degree convention. In formal polynomial calculus a
seven-vertex graph has refutation degree four and recovery degree
four at three vertices but five at the other four.
\end{abstract}

\noindent\textbf{Keywords.} Tseitin formulas, polynomial calculus,
carving width, parity constraints.

\section{When can a missing equation be recovered?}\label{sec:intro}

Let $G=(V,E)$ be a connected loopless finite graph on at least two
vertices. Parallel edges have distinct variables. Put a bit $x_e$ on
each edge and prescribe a charge $a_v\in\F_2$ at each vertex. The
Tseitin equations are
\begin{equation}\label{eq:stars}
            \bigoplus_{e\in J_v}x_e=a_v,\qquad
            J_v=\delta\{v\},\qquad v\in V ,
\end{equation}
where $\delta X$ consists of the edges with just one endpoint in $X$.
If the total charge is odd, summing gives $0=1$. Delete the equation
at $v$. The others force
\begin{equation}\label{eq:target}
             \bigoplus_{e\in J_v}x_e=\bigoplus_{u\ne v} a_u .
\end{equation}
This is the \emph{consistent completion}. For an odd initial total,
it reverses the deleted charge. It is attainable, since for any even
total one can set the edges off a spanning tree to zero and solve
towards the root from the leaves.

Suppose we can refute the full system at degree $r$ over a field
of characteristic different from two. Can we still derive \eqref{eq:target} at the
same degree without using the deleted equation? A refutation may use
that equation many times. Even the choice of how to split one large
cut between two monomials can prevent the next inference. We prove
that every omission works for complete tables.

The difficulty occurs at one specific width. A known bound
\cite{PS} leaves two consecutive candidate degrees when the carving
width is even and the star sizes are sufficiently small. We decide
between them using only cuts of the graph. If products are charged
before reducing squares, the conclusion about all omissions changes.
Theorem~\ref{thm:seven} gives two different recovery degrees on
a single graph.

\subsection{The degree convention and the cut test}

Write $\Delta=\Delta(G)$ and $f(X)=|\delta X|$. Throughout, $r$ is
a positive integer and $K$ is a field of characteristic different from
two. For each edge use the sign $y_e=(-1)^{x_e}$ and write
$y_A=\prod_{e\in A}y_e$. We use \emph{reduced polynomial calculus}
in
\[
          K[y_e:e\in E]/(y_e^2-1:e\in E).
\]
The monomials $y_A$ form a basis. The degree of a nonzero line is
the largest $|A|$ occurring with nonzero coefficient. Lines are
polynomials asserted to be zero. The rules allow linear combinations
and multiplication by a single $y_e$, provided the resulting reduced
line has degree at most $r$. All premises used must fit as well.
Refutation means deriving $1$.

A \emph{complete table} on $J$ lists, as zero polynomials, the
indicators of every assignment $b\in\F_2^J$ violating its parity equation.
The indicator of $b$ is
\[
                p_b=2^{-|J|}\prod_{e\in J}(1+(-1)^{b_e}y_e).
\]
Recovery of a table means deriving each of these lines for the
required charge. We first assume $r\ge\Delta$.

A carving decomposition is a tree of maximum degree at most three whose
leaves correspond bijectively to $V$. Each tree edge displays a
bipartition of $V$. Its order is the cut size of either side, including
at leaves. The least possible maximum order is the \emph{carving
width} $\cw(G)$ \cite{ST}. We use the following variation, involving
only sizes of cuts of $G$.

\begin{definition}[Tree criterion]\label{def:cut}
Use a tree with leaf set $V$ and no degree-two nodes. Require every
tree edge to have order strictly less than $2r$. At each internal
node with $k\ge4$ branches require a cyclic order $X_0,\ldots,X_{k-1}$
of their leaf sets such that
\begin{equation}\label{eq:interval}
  f(X_i)\ \text{is even},\qquad
  f(X_i\cup\cdots\cup X_{i+j-1})=2r\quad(2\le j\le k-2)
\end{equation}
for all $i$, with cyclic subscripts. A trivalent node has no further
condition. A single edge is allowed.
\end{definition}

\begin{theorem}[Refutation and recovery]\label{thm:main}
Let $r\ge\Delta$ and let the total charge be odd. The following are
equivalent at reduced degree at most $r$.
\begin{enumerate}
\item The complete vertex tables admit a refutation.
\item $G$ has a tree as in Definition~\ref{def:cut}.
\item For every vertex $v$, its consistent completion can be recovered
from the other tables alone.
\item This recovery is possible for at least one vertex.
\end{enumerate}
One tree works for all roots $v$, all remaining charges and all such
fields. A tree can be found, or its absence decided, in time
$(2+|V|+|E|)^{O(r)}$.
\end{theorem}

For $\cw(G)<2r$ a carving decomposition already passes the test.
Conversely a node of higher valency can be expanded into a path of
trivalent nodes, keeping its branches in order. Each new cut separates
a consecutive interval from its complement and has order $2r$.
Consequently refutation requires $\cw(G)\le2r$. The issue at
equality is whether \emph{all} the cuts of order $2r$ needed in a
binary decomposition can be handled inside cyclically ordered nodes.

\begin{corollary}\label{cor:degree}
For an odd total charge, the minimum reduced refutation degree
of the complete tables equals
the minimum recovery degree at each vertex. With $w=\cw(G)$ it lies
in
\[
  \left[\max\{\Delta,\lceil w/2\rceil\},\
        \max\{\Delta,\lfloor w/2\rfloor+1\}\right].
\]
Whenever these endpoints differ, the lower endpoint is attained
exactly when the tree criterion holds there.
\end{corollary}
\begin{proof}
Every proper subsystem has a solution by the spanning-tree argument following
\eqref{eq:target}. A refutation must therefore use a line at each
vertex. For recovery, if a second vertex were also unused, one could
choose the wrong charge at the target and adjust that second charge
to get an even total. The target indicators themselves have full star
degree. Thus $\Delta$ is a lower bound in both cases. Apply the
theorem and the two tree observations above.
\end{proof}

\subsection{Scope and earlier results}

The technical note
of Prespatial Labs~\cite{PS}, Sections~1--6, gives the signed
closure, the interval for balanced binomials and its transfer to
standard binomials and clauses. It records examples at both endpoints
and asks for the rule at even width. We use its reduced degree
convention. Our criterion decides that choice for complete tables
and standard binomials $1-(-1)^c y_J$. For one balanced binomial per vertex it works
whenever $\Delta<2r$, including $r<\Delta$.
For $\Delta=2r$ even the graph and the charges together can
fail to determine the answer for prescribed balanced binomials.
Proposition~\ref{prop:split} gives an exact example for every $r\ge2$.

The use of signed monomial equivalences in polynomial calculus goes
back to Buss, Grigoriev, Impagliazzo and Pitassi~\cite{BGIP}.
For binary merging of parity consequences along a carving in
resolution see Beame, Beck and Impagliazzo~\cite[Corollary~60]{BBI}.
The separation argument below is related to the shifting of
separations and the duality between trees and tangles
\cite{DO,DOG}. We prove the needed version directly, because
a shift here must preserve the simultaneous placement of the
monomials at a node of arbitrary valency.

Section~\ref{sec:signed} explains why a loose cut can be moved
between monomials. Sections~\ref{sec:orient} and~\ref{sec:walk}
construct a tree from the existence of a refutation. The essential step
is to show that a shortest negative walk with a secondary minimality
condition visits each graph vertex in just one of its labels.
Section~\ref{sec:cut} removes the monomials from the certificate
and gives the search algorithm. Section~\ref{sec:cubic} characterizes
degree-three refutability for simple cubic graphs of order at least fourteen in which
each cut of size below six has a shore of at most three vertices. Sections~\ref{sec:words}
and~\ref{sec:formal} distinguish two further rules for multiplication.

\section{Signed relations and cyclic inferences}\label{sec:signed}

Call $A\subseteq E$ with $|A|\le r$ an \emph{index}. Write
$A\rel{s}B$ for the assertion $y_A-sy_B=0$, where $s=\pm1$.
Here and below $\sd$ denotes symmetric difference. Given parity
equations on sets $J$ of size at most $r$, use these signed rules.
\begin{enumerate}
\item For charge $c$ on $J$, start with $A\rel{(-1)^c}J\setminus A$
for every $A\subseteq J$.
\item Use positive identities, symmetry and concatenation,
multiplying signs along a path.
\item Toggle $e$ on both sides, replacing $A,B$ by
$A\sd\{e\},B\sd\{e\}$, if both new indices fit.
\end{enumerate}
For a binomial input we start just with the supplied pairs.
The following form of the signed closure argument
\cite{BGIP,PS} will also be useful for other multiplication rules.

\begin{lemma}[Signed closure]\label{lem:signed}
A negative loop $A\rel{-1}A$ is equivalent to refutation.
Without a negative loop, the derivable space is precisely the
span of the signed differences in the closure, and it contains
a binomial $y_A-sy_B$ exactly when $A\rel{s}B$.
Under the same no-negative-loop hypothesis, a complete table
of charge $c$ on $J$, $|J|\le r$, is derivable exactly when
$\emp\rel{(-1)^c}J$.
\end{lemma}
\begin{proof}
On the cube on $J$, multiplication by $y_J$ interchanges
$y_A$ and $y_{J\setminus A}$. The eigenspace of eigenvalue
$-(-1)^c$ has two spanning sets. In the point basis it consists
of functions supported on the violating assignments. In the
monomial basis it is spanned by the initial differences above.
The change of basis is invertible since $2$ is a unit.
Thus each starting relation follows by linear combination.
All other rules are legal, and a negative loop yields $2y_A$.
After division by two, toggling off the bits gives $1$.

In the absence of negative loops, each connected component of
indices has consistent signs $\eta_A$ relative to a fixed base
index. Within it, the differences span exactly the hyperplane
$\sum_A\eta_A u_A=0$ on coefficients. Indeed, differencing each
index against one chosen index eliminates every other coordinate.
The same description holds on any subset of the component,
since concatenation supplies the direct differences there.

Multiplication by $y_e$ permutes the monomial basis on the full
cube. If the product fits, every nonzero term has a legal toggle.
Express the line on its support by the preceding hyperplane
argument and toggle the corresponding differences. This proves
closure under multiplication. The span excludes $1$ and its
two-term relations have exactly the prescribed signs. A relation
from $\emp$ to $J$ gives all splits by toggles within $J$.
The eigenspace description proves the last claim.
\end{proof}

\begin{remark}\label{rem:loop}
The hypothesis on loops matters for the last assertion. At $r=2$
take two vertices joined by parallel edges $e,f$, with opposite
charges. From $1$ the calculus can generate any permitted monomial
and hence either table on $\{e\}$. Yet the only differences of
indices in the signed closure are $\emp$ and $\{e,f\}$. Toggling
preserves a difference and concatenation takes symmetric differences.
Thus neither sign relates $\emp$ to $\{e\}$. In the recovery
problem the premises left after a deletion are satisfiable, so a
negative loop cannot occur.
\end{remark}

\begin{lemma}[Moving a relation]\label{lem:loose}
A relation with difference $D=A\sd B$ of size less than $2r$
can be moved, with the same sign, to every pair of indices with
difference $D$. If $|D|=2r$, no one-bit toggle is possible.
\end{lemma}
\begin{proof}
Remove common bits. For a partition of $D$ the permitted sizes
of the first part are the integers from $\max(0,|D|-r)$ to
$\min(r,|D|)$. If $0<|D|<2r$ there are at least two consecutive
sizes. Move the first part to the desired size and then exchange
bits, one at a time, starting each exchange in a direction with
room. Reinsert the desired common bits. For $D=\emp$ only
the common bits matter. At $2r$ both indices are disjoint
$r$-sets and every toggle overfills one of them.
\end{proof}

For example, at $r=3$ one can move $\{1,2\}\sim\{3,4,5\}$
through $\{1,2,3\}\sim\{4,5\}$ to $\{1,3\}\sim\{2,4,5\}$,
keeping the sign. Adding a sixth bit to the original first set
prevents the first move and every alternative first move.

\subsection{Keeping the two ends of a tight cut in place}

For the graph argument in Sections~\ref{sec:signed}--\ref{sec:cut} assume only $\Delta<2r$. Write
$a(X)=\bigoplus_{v\in X}a_v$. At each supplied vertex take
one relation
\[
         A_v\rel{(-1)^{a_v}} J_v\setminus A_v,\qquad
         |A_v|,|J_v\setminus A_v|\le r .
\]
A balanced split, with sizes differing by at most one, always
fits. Lemma~\ref{lem:loose} makes the choice immaterial.
A set $X\subseteq V$ is \emph{loose} if $f(X)<2r$. A cut of order
$2r$ is \emph{tight}.

\begin{definition}[Cyclic inference]\label{def:cycle}
A partition of $V$ into loose parts is admissible if the parts
can be ordered cyclically as $X_0,\ldots,X_{k-1}$ and there are
indices $h_0,\ldots,h_{k-1}$ satisfying
\begin{equation}\label{eq:cycle}
                   \delta X_i=h_i\sd h_{i+1}\qquad(i\bmod k).
\end{equation}
An admissible tree has leaves labelled by nonempty sets partitioning
$V$. All its edges give loose cuts. At each internal node the
unions of the labels in the different branches form an admissible
partition. We allow a one-leaf tree and suppress degree-two nodes.
In a \emph{singleton tree} the leaves are the individual vertices.
\end{definition}

There is a routing interpretation of \eqref{eq:cycle}. Put the
parts around a ring and use $h_i$ on the link entering $X_i$.
Each edge between two parts changes membership precisely there.
It uses one of the two arcs between its endpoints, as in
Figure~\ref{fig:ring}. Edges internal
to a part may be dropped from all indices. Thus the local test
is a unit-demand ring loading problem with capacity $r$ on
each link \cite{SSW}. Parallel edges can use different arcs.

\begin{proposition}\label{prop:main}
Assume $\Delta<2r$ and odd total charge. Give one fitting
split binomial at each vertex. At reduced degree at most $r$,
refutation is equivalent to the existence of an admissible
singleton tree. Both are equivalent to recovering one fitting
split of the completion at some vertex. Whenever these conditions
hold one can recover every fitting split at every omitted vertex.
\end{proposition}
\begin{proof}[Proof from a tree]
Root the tree at the omitted leaf. In each branch with leaf set
$X$ derive a relation with difference $\delta X$ and sign
$(-1)^{a(X)}$. At an internal node rotate the cycle so the parent
direction is last. Move each child relation to its assigned pair
$h_i,h_{i+1}$ by Lemma~\ref{lem:loose}. Concatenation leaves
the two indices for the parent direction and multiplies the
child signs. A partial concatenation can be tight. Its indices
are already in position for the next step.

The last relation has difference $J_v$ and sign
$(-1)^{a(V\setminus\{v\})}$. It can be moved to any requested
split. This calculation works for arbitrary remaining charges.
Conversely, recovery at one vertex gives a signed relation by
Lemma~\ref{lem:signed}, since the remaining system has a solution.
Move it to the prescribed pair by Lemma~\ref{lem:loose}. Restoring
the omitted input now puts opposite signs on this same pair. This gives a negative
loop. The implication from refutation to a tree occupies the next
two sections.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.95,every node/.style={font=\small}]
\foreach \i in {0,1,2,3,4}{
  \coordinate (p\i) at (90-72*\i:1.67);
}
\draw[thick] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
\draw[highlight,line width=2.1pt] (p4)--(p0)--(p1);
\foreach \i in {0,1,2,3,4}{
  \node[circle,draw,inner sep=2.2pt,fill=white] at (p\i) {$\i$};
  \node at (126-72*\i:1.74) {$h_{\i}$};
}
\node[align=left,text width=8.2cm,anchor=west] at (2.95,0) {
 \textbf{Two steps at a five-way node}\\[4pt]
 $h_0=\{40,30,41\}$\\[2pt]
 $h_1=\{01,41,02\}$\\[2pt]
 $h_2=\{12,02,13\}$\\[5pt]
 Consecutive indices share one edge. The relation
 from $h_0$ to $h_2$ uses six different edges.
 It can be extended directly from $h_2$.};
\end{tikzpicture}
\caption{A cyclic inference for the split binomials of $K_5$ at
$r=3$. Write $ij$ for the edge between $i$ and $j$. Each edge
takes the shorter arc. The highlighted links carry edge $41$.
The remaining indices are cyclic shifts. Complete tables here
would require degree four.}
\label{fig:ring}
\end{figure}

\section{Orienting the loose cuts}\label{sec:orient}

To prove necessity, suppose that there is no admissible singleton
tree. We will select one shore of each loose cut so that no
admissible partition consists entirely of selected shores. The same
argument works if we restrict all internal nodes to be trivalent.
This restricted version will be used in Section~\ref{sec:formal}.

\begin{lemma}[Enlarging a leaf along a minimum cut]\label{lem:rr-shift}
Let $S$ be a leaf of an admissible tree and let $S\subseteq C$ satisfy
\[
                     f(C)=\min_{S\subseteq U\subseteq C} f(U).
\]
One may replace $S$ by $C$ and every other leaf $L$ by $L\setminus C$, deleting empty leaves, to obtain an admissible tree.
\end{lemma}
\begin{proof}
There are $f(C)$ edge-disjoint paths from $S$ to $V\setminus C$, ending with the distinct edges of $\delta C$ and having interiors in $C\setminus S$. Indeed these are the source and sink sets for the indicated minimum cut, with unit edge capacities. To see integrality directly, augment along residual paths by one unit with opposite flows cancelled. When there is no augmenting path the reachable set has cut size equal to the flow. Remove cycles and stop paths at the first exit, starting afresh at their last vertex of $S$. Each exit edge is used. For $C=V$ the conclusion is immediate.

Map each edge on a path to its last edge, every edge with both ends outside $C$ to itself, and all remaining edges to zero. Extend by binary linearity to edge sets, so repeated images cancel. This map does not increase cardinality. On a cut it acts by the parity of path crossings. For any union of leaves $D$ it therefore sends $\delta D$ to the cut of $D\setminus C$ if $S$ is absent and to the cut of $D\cup C$ if $S$ is present. Apply the same map to every index at every node. All cyclic equalities survive and no tree edge increases its order. Take the minimal subtree spanning the surviving labelled leaves,
or a single leaf if only one label survives. At each retained node
the deleted directions have empty leaf sets after the replacement,
so their successive indices are equal. Remove these repetitions
and suppress nodes of degree two. This preserves the required
bipartitions and all remaining cycles.
\end{proof}

\Needspace{10\baselineskip}
\begin{lemma}[A consistent choice of shores]\label{lem:rr-tangle}
If there is no admissible singleton tree, a family $\cT$ of loose sets exists with these properties.
\begin{enumerate}
\item It contains the empty set and all singletons, is downward closed among loose sets, and contains exactly one of $X,V\setminus X$ for every loose $X$.
\item No collection of at most three members covers $V$. If two members have loose union, this union is a member.
\item No admissible partition has all its parts in $\cT$.
\end{enumerate}
Call its members small.
\end{lemma}
\begin{proof}
Choose a maximal family of loose sets containing the empty set and singletons, downward closed among loose sets, such that no admissible tree has all leaves in the family. Such a family exists by finiteness and the hypothesis, since initially we can take just the empty
set and the singletons. It excludes $V$ and excludes two complementary sets by the one-leaf and two-leaf trees. A single internal node also excludes every admissible partition in the family.

If both shores of a loose bipartition are outside the family, choose inclusion-minimal excluded loose sets $S,T$ contained in its two sides. Adding $S$ alone preserves downward closure. Hence there is an admissible tree whose only leaf outside the old family is $S$, occurring once by disjointness. Obtain another such tree for $T$. Minimize $f(C)$ over $S\subseteq C\subseteq V\setminus T$. This cut is loose, as the original bipartition is a candidate. Lemma~\ref{lem:rr-shift} enlarges $S$ to $C$ and, in the other tree, $T$ to $V\setminus C$. The minimum property holds on both sides by taking complements. Every other surviving leaf is a loose subset of an old member. Remove the two enlarged leaves and join their former neighbors by an edge. The directions on each side see precisely the same unions as before, including when one former neighbor is a leaf. This contradicts the defining property and proves the orientation assertion.

If at most three members cover $V$, shrink them to a disjoint cover. For any overlapping pair $D,F$,
\[
          f(D\setminus F)+f(F\setminus D)\le f(D)+f(F).
\]
Thus one member can lose the intersection without increasing its order. Downward closure applies, the cover persists and the sum of sizes decreases. A partition into at most three loose parts is always admissible.
For two parts split the common cut between the two indices. In the three-part case take the edge sets between the three pairs of parts as indices, in cyclic order. If an index has size $r+d$ with $d>0$, toggle the same $d$ of its bits in all three indices. The other two fit because each pairwise union has size less than $2r$. The resulting partition is impossible, using a single node for three parts and the degenerate trees for one or two. Finally a loose union of two small sets has to be small, since otherwise its complement would give a three-set cover.
\end{proof}

\begin{remark}\label{rem:trivalent}
When only trivalent internal nodes are allowed, the shift never
increases valency and the gluing preserves the remaining degrees.
The same proof gives properties (i) and (ii) and excludes all
partitions into at most three small sets. We shall use the
consequence that if $X,Y$ are small and $X\sd Y$ is loose,
then it too is small. Otherwise $X,Y,V\setminus(X\sd Y)$ cover $V$.
\end{remark}

\section{A shortest negative walk gives a partition}\label{sec:walk}

\subsection{Saturation and minimum representatives}

Assume throughout this section that $a(V)=1$ and $\Delta<2r$.
Suppose there is no admissible singleton tree, and take $\cT$ from Lemma~\ref{lem:rr-tangle}. On the indices join $h$ to $h'$ whenever $h\sd h'=\delta X$ is a loose cut. There is a unique small choice of $X$ by connectedness and the orientation property. Label the edge by $X$, and give it sign $(-1)^{a(X)}$ where $a(X)=\sum_{v\in X}a_v$ in $\F_2$. Allow positive identity loops. The symmetric difference of the labels on a closed walk is either $\varnothing$ or $V$, as its cut vanishes. The latter case is exactly a negative walk.

\begin{lemma}[A negative walk is necessary]\label{lem:rr-walk}
Refutation at reduced degree at most $r$ implies a negative closed walk in this graph.
\end{lemma}
\begin{proof}
In its absence, the signed path relation has consistent signs and contains all the initial relations, since singletons are small. It is closed under symmetry and concatenation. For endpoints connected by a path their difference is a cut. If loose, the direct edge has precisely the path sign. A permitted simultaneous toggle keeps the difference, hence gives the same signed edge at the new positions. If the difference has size $2r$, the indices are disjoint $r$-sets and no single-bit toggle fits on both. This proves closure under the signed rules of Section~\ref{sec:signed}. Lemma~\ref{lem:signed} now precludes a refutation.
\end{proof}

Assume henceforth that refutation is possible.
Choose a shortest negative closed walk, minimizing also the sum of its label cardinalities among walks of that length. Write
\[
          h_0,\ h_1,\ \ldots,\ h_{k-1},\ h_k=h_0,\qquad
          \delta X_i=h_i\sd h_{i+1},\qquad
          \mathop{\triangle}_{i=0}^{k-1} X_i=V .
\]
All indices below are cyclic. At most three labels cannot cover $V$ by
Lemma~\ref{lem:rr-tangle}, so $k\ge4$. An edge between nonconsecutive positions, including an identity loop for equal indices, would split the walk into two shorter closed walks, one negative. Every pair difference is a cut, so every nonconsecutive pair is at distance $2r$. Consequently
\begin{equation}\label{eq:rr-saturation}
       |h_i|=r,\qquad h_i\cap h_j=\varnothing
                  \ \text{for nonconsecutive }i,j .
\end{equation}
Consecutive indices overlap. In particular a graph edge occurs in at most two indices, and if two, they are consecutive.

\begin{lemma}[Minimum size in a cut coset]\label{lem:rr-ground}
For every index on the walk and every $D\subseteq V$,
\begin{equation}\label{eq:rr-ground}
               2|h_i\cap\delta D|\le f(D).
\end{equation}
\end{lemma}
\begin{proof}
Otherwise $h'=h_i\sd\delta D$ has size less than $r$. It is adjacent to every index on the walk since all these differences are cuts of size less than $2r$. Take the triangles from $h'$ to each successive pair of the walk. None is negative by the three-set cover property. Multiplying their signs cancels every edge to $h'$ twice and gives a positive walk, a contradiction.
\end{proof}

For $u\in V$ let $I(u)=\{i:u\in X_i\}$, of odd cardinality. For an edge $e=uv$ of $G$, the symmetric difference $I(u)\sd I(v)$ records the changes in the cyclic indicator of $e\in h_i$. By~\eqref{eq:rr-saturation} this set is empty, or consists of two positions at cyclic distance one or two. In particular an edge occurring only in $h_i$ changes positions $i-1,i$, and an edge occurring in $h_i,h_{i+1}$ changes $i-1,i+1$.

\subsection{Eliminating overlaps}

The walk counts each vertex an odd number of times. We show
that every count is one. First we rule out an overlap at neighboring
positions by moving a single index. A more distant overlap requires
a separate analysis of the shortest gap between two occurrences.

Write $e(D,F)$ for the number of edges between disjoint sets $D,F$. We use the identity
\begin{equation}\label{eq:rr-account}
 f(P\cup X)=f(P)+f(X)-f(P\cap X)-2e(P\setminus X,X\setminus P).
\end{equation}

\begin{lemma}[Growing a consecutive interval]\label{lem:rr-grow}
No small set $P$ contains two consecutive labels $X_{i-2},X_{i-1}$ in their entirety.
\end{lemma}
\begin{proof}
Set $X=X_i$. The set $D=h_i\setminus h_{i+1}$ has $f(X)/2$ edges. Every such edge also crosses either $X_{i-1}$ or $X_{i-2}$. Indeed it lies only in $h_i$, or in $h_{i-1},h_i$. In either case at least one endpoint is in $P$. If $\ell$ of these edges have their $X$-endpoint in $P\cap X$, then $f(P\cap X)\ge2\ell$ by~\eqref{eq:rr-ground}. All remaining edges of $D$ join $X\setminus P$ to $P\setminus X$. Consequently \eqref{eq:rr-account} gives
\[
 f(P\cup X)\le f(P)+2|D|-2\ell-2(|D|-\ell)=f(P).
\] If $P$ were small, the loose union rule would keep it small after adjoining $X_i$. Continue round the walk to obtain the impossible small set $V$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Consecutive labels are disjoint]\label{lem:rr-next}
For every $i$ we have $X_i\cap X_{i+1}=\varnothing$.
\end{lemma}
\begin{proof}
Write, with disjoint pieces, $X_0=A\cup W$, $X_1=B'\cup W$ with $W$ their intersection and let $C$ be the remaining vertices. Suppose $W$ is nonempty. Put $p=e(W,C)$ and $q=e(W,A\cup B')$. We have $f(A\cup B')=2r$ by~\eqref{eq:rr-saturation}. The union $X_0\cup X_1$ cannot be loose by Lemma~\ref{lem:rr-grow} and the loose union rule. Hence
\[
                 2r\le f(X_0\cup X_1)=2r+p-q.
\]
Every edge from $W$ to $C$ belongs to $h_1$, as it crosses both indicated cuts and $h_0,h_2$ are disjoint. Applying~\eqref{eq:rr-ground} at $W$ gives $2p\le p+q$. Thus $p=q$ and $|h_1\cap\delta W|=p$. Replace $h_1$ by $h_1\sd\delta W$, still of size $r$. The two new labels are $A,B'$. They are loose because
\[
              f(A)-f(X_0)=e(W,A)-e(W,B')-p\le0
\]
and likewise for $B'$. They are small by downward closure. Their symmetric difference equals the old one. This gives a negative walk of the same length with smaller total label size.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[No repeated position of a vertex]\label{lem:rr-far}
The labels of the chosen walk are pairwise disjoint.
\end{lemma}
\begin{proof}
If there is a repetition, let $g$ be the smallest cyclic distance between two positions marking the same vertex. Rotate and reverse the walk if needed so that $W=X_0\cap X_g\ne\varnothing$. We have $g\ge2$ by Lemma~\ref{lem:rr-next}. A vertex in $W$ has an odd number of marks and hence at least three. Consecutive marks of that vertex around the circle are at least $g$ apart. Thus
\begin{equation}\label{eq:rr-gap}
                          k\ge3g .
\end{equation}

Write, with disjoint pieces, $X_0=A\cup W$, $X_g=B'\cup W$ and $M=X_1\cup\cdots\cup X_{g-1}$. These middle labels are mutually disjoint and disjoint from $X_0,X_g$ by minimality of $g$. Let $C$ be the complement of $A\cup B'\cup W\cup M$. Set
\[
            x=e(W,B'),\qquad y=e(W,A),\qquad p=e(W,C).
\]
We record exactly where the edges of $\delta W$ occur.
\begin{enumerate}
\item There is no edge from $W$ to $M$. It would change both $0,g$ and a middle position. An edge to $C$ changes $0,g$, so it is possible only for $g=2$ and then lies precisely in $h_1,h_2$, using $k\ge6$.
\item An edge from $W$ to $B'$ changes $0$ and retains $g$. Its other changed position must be $-1$ or $-2$. Indeed $1$ and $2$ are either middle positions impossible at both ends or the retained position $g$. Thus it occurs in $h_0$ and possibly $h_{-1}$. Likewise an edge from $W$ to $A$ occurs in $h_{g+1}$ and possibly $h_{g+2}$. The indicated groups of indices are separate by~\eqref{eq:rr-gap}.
\end{enumerate}
In particular $f(W)=x+y+p>0$, since $W$ is nonempty, proper and the graph is connected. Formula~\eqref{eq:rr-ground} at $h_0,h_{g+1}$ gives $|x-y|\le p$. Also $p\le x+y$, using $h_1$ when $g=2$. The symmetric difference of the interval labels $X_0,\ldots,X_g$
is $A\cup M\cup B'$. Its cut is $h_0\sd h_{g+1}$. Since
$3\le g+1\le k-2$, this cut has size $2r$ by~\eqref{eq:rr-saturation}. Consequently, comparing the cuts before and after moving $W$,
\begin{equation}\label{eq:rr-account2}
\begin{aligned}
 f(C)&=2r+p-x-y,\\
 f(A)&=f(X_0)+y-x-p,&
 f(B')&=f(X_g)+x-y-p .
\end{aligned}
\end{equation}
Both $A$ and $B'$ are therefore loose and small.

\paragraph{The case $p=x+y$.}
Here $p>0$ and $g=2$. Each of $h_1,h_2$ contains precisely the $p$ edges to $C$ among the edges of $\delta W$. Replacing both indices by their symmetric differences with $\delta W$ preserves their sizes. The middle label stays unchanged and the end labels become $A,B'$. Both occurrences of $W$ disappear from the interval. The sign remains negative and the sum of label sizes decreases, a contradiction.

\paragraph{The case $p<x+y$.}
By~\eqref{eq:rr-account2} the union of the interval is loose. It contains consecutive labels and hence cannot be small by Lemma~\ref{lem:rr-grow}. Thus $C$ is small. If $p>0$ we must have $g=2$, and $M=X_1$ is itself small. Since $f(X_0\cup M)=f(M\cup X_2)=2r$ and $W$ has no edge to $M$,
\[
            f(A\cup M)=2r+y-x-p,\qquad
            f(B'\cup M)=2r+x-y-p .
\]
At least one of these two sets is loose and hence small. The first would cover $V$ together with $X_2,C$, and the second together with $X_0,C$. Both alternatives contradict Lemma~\ref{lem:rr-tangle}.

There remains $p=0$, so $x=y>0$. The index $h'_0=h_0\sd\delta W$ has size $r$ because exactly $x$ of the $x+y$ edges were in $h_0$. Use the closed walk
\[
                      h'_0,\ h_1,\ldots,h_g,\ h_{g+1},\ h'_0 .
\]
Its first label is $A$ and the middle labels through $X_g$ are unchanged. The closing difference is $\delta C$, since the interval now counts $W$ once. Its labels $A,X_1,\ldots,X_g,C$ are small and cover $V$ disjointly, allowing an empty label. The walk is negative and has length $g+2<k$ by~\eqref{eq:rr-gap}. This last contradiction proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:main}]
If refutation were possible without a tree, Lemmas~\ref{lem:rr-tangle} and~\ref{lem:rr-walk} would provide the chosen walk. Its labels cover $V$ by odd multiplicity. By Lemma~\ref{lem:rr-far} they are disjoint. The indices of the walk now witness an admissible partition into small parts, contrary to Lemma~\ref{lem:rr-tangle}. Empty parts, if any, just repeat an index and may be deleted. Thus refutation implies the existence of the required tree. 
\end{proof}

\section{A certificate using only cuts}\label{sec:cut}

\subsection{Removing the indices}

The indices serve two purposes. They permit the proof by shifting
and they specify which two monomials can be concatenated. For
verification of the tree itself we can recover them from cuts.

\begin{proposition}\label{prop:numeric}
An admissible singleton tree exists if and only if the tree
criterion of Definition~\ref{def:cut} holds.
\end{proposition}
\begin{proof}
At a node of valency $k\ge4$, call a pair of nonconsecutive
indices a diagonal. If $|h_i\sd h_j|<2r$ on a diagonal, split
the node into two nodes joined by a new edge. The branches
$X_i,\ldots,X_{j-1}$ go to one side, the rest to the other.
The new edge displays the cut $h_i\sd h_j$ by telescoping
\eqref{eq:cycle}. The two arcs of the old cycle, each closed
by this diagonal, witness admissibility at the two new nodes.
Repeat until every diagonal is tight. The process terminates
because each split increases the number of internal nodes and
neither new node has degree below three.

At any remaining node of valency at least four, each index has
a nonconsecutive partner. Thus all indices have size $r$,
so every branch has even cut size. Each interval in
\eqref{eq:interval} has cut given by a diagonal, proving necessity.

Conversely, trivalent nodes are admissible by the three-part
argument in Lemma~\ref{lem:rr-tangle}. Consider $k\ge4$ and put
\[
              f_i=f(X_i),\qquad c_i=r-f_i/2\ge1 .
\]
Let $D_i$ be the edge set between $X_{i-1}$ and $X_i$. Counting
edges in a two-part interval gives
\[
         |D_i|=(f_{i-1}+f_i-2r)/2=r-c_{i-1}-c_i .
\]
For $k\ge5$ let $C_i$ be the edges between $X_{i-1}$ and $X_{i+1}$.
The two overlapping intervals of length two give
\begin{align*}
 2|C_i|&= f(X_{i-1}\cup X_i)+f(X_i\cup X_{i+1})\\
        &\hspace{12mm}-f_i-f(X_{i-1}\cup X_i\cup X_{i+1})=2c_i .
\end{align*}
For $k=4$ the last cut has size $f_{i+2}$, and the edges between
these opposite parts number $c_i+c_{i+2}$. Split them arbitrarily
into $C_i,C_{i+2}$ of these respective sizes, once per opposite pair.

The edges assigned at $X_i$ already number
$|D_i|+|D_{i+1}|+c_{i-1}+c_{i+1}=f_i$.
Hence there are no unaccounted cross edges. Now set
\begin{equation}\label{eq:sets}
             h_i=D_i\cup C_{i-1}\cup C_i .
\end{equation}
Each has size $r$. The common set $C_i$ cancels, leaving
\[
 h_i\sd h_{i+1}
    =D_i\sqcup D_{i+1}\sqcup C_{i-1}\sqcup C_{i+1}
    =\delta X_i .
\]
For $k=4$ the last two terms are the two pieces of the edges
from $X_i$ to the opposite part.
\end{proof}

\begin{corollary}[Short intervals suffice]\label{cor:local}
In Definition~\ref{def:cut}, keep the strict bound on all tree
edges. At a node with four branches check the evenness of the four
orders and the cuts of consecutive pairs. At a node with at least
five branches it suffices to check that every two and every three
consecutive branches have union of cut size $2r$.
Thus the tree with cyclic orders can be verified by $O(|V|)$
cut-size queries, independently of $r$.
\end{corollary}
\begin{proof}
For $k\ge5$, subtracting the parity of a consecutive pair from
that of a triple shows that each branch has even order. The
construction of \eqref{eq:sets} used only these short intervals.
Each edge in a $D_i$ occurs in one index, and each edge in a
$C_i$ occurs in two consecutive indices. Nonconsecutive indices
are therefore disjoint $r$-sets. Their difference has size $2r$,
which gives every longer interval required by \eqref{eq:interval}.
Sum the valencies over the nodes for the query count.
\end{proof}

For $k=4$ the evenness check matters. In $K_4$ at $r=2$ all
two-part cuts of the singleton partition have size four, but
each star has size three. A cyclic placement at this node would
require four indices of size two and hence even star sizes.
This example concerns split binomials.

\Needspace{11\baselineskip}
\subsection{Constructing and checking a tree}

\begin{proposition}[Search on the actual edge set]\label{prop:rr-search}
One can construct the common tree or decide it does not exist in
time $(2+|V|+|E|)^{O(r)}$. The tree and cyclic orders have
$O(|V|)$ entries. Keeping the witnessing indices as well uses
at most $O(r|V|)$ additional edge identifiers.
\end{proposition}
\begin{proof}
Fix a root vertex $v$. Enumerate edge sets of size at most $2r$ and solve for a shore omitting $v$ by propagating binary differences along the graph and checking all edges. This enumerates all such shores without duplication by connectedness. Process nonempty loose shores $S$ in increasing size. Store a branch with output $\delta S$ if it is constructible. Singletons are initial branches.

For a nonsingleton try each index $h$ as the start of the child sequence at the new node. A prefix $P\subseteq S$ of the sequence has current index $h\sd\delta P$. Start with $P=\varnothing$. Append any previously successful nonempty proper shore $Q\subset S$ disjoint from $P$ if
\[
                       |h\sd\delta(P\cup Q)|\le r .
\]
The new prefix is $P\cup Q$. Every visited prefix has cut size at most $2r$ and was enumerated. For fixed $S,h$ the same prefix needs only one record since its index is determined. At $P=S$ close the cycle by the parent direction of cut $\delta S$. Save the successful predecessor sequence. The converse follows by reading the child directions consecutively after the parent in any admissible tree. Thus success on $V\setminus\{v\}$ is exact. Attach the root
leaf there, using a single edge if $|V|=2$. There are at most $\sum_{i\le 2r}\binom{|E|}{i}$ candidate shores
and at most $\sum_{i\le r}\binom{|E|}{i}$ indices. With $L,H$
denoting these two bounds, respectively, at most $HL^3$ choices
of $(h,S,P,Q)$ are examined. All work per choice is polynomial
in the graph size.

Expansion of the stored choices never repeats a vertex, since children partition their parent. Suppressing degree-two nodes leaves at most $|V|-2$ internal nodes, with linearly many incident directions overall. A verifier checks the leaf bijection, the cut sizes and~\eqref{eq:cycle}. At any new root the construction in Proposition~\ref{prop:main} uses $|V|-1$ leaf equations and $|V|-2$ binary concatenations, plus translations within loose differences. In particular no new global search is required for the other omissions.
\end{proof}

The splitting procedure of Proposition~\ref{prop:numeric} can also be applied to the output tree.
There are only linearly many refinements, since each adds an
internal edge and all internal degrees are at least three.
Together with Lemma~\ref{lem:signed} and Proposition~\ref{prop:main}
this proves Theorem~\ref{thm:main}. The time bound for finding a certificate is polynomial for
each fixed $r$. Corollary~\ref{cor:local} counts cut queries
for verifying an already supplied tree, with a cyclic order at
each node. It does not charge a graph traversal as a single
arithmetic operation.

\Needspace{9\baselineskip}
\begin{corollary}[Blocks]\label{cor:block}
For $r\ge\Delta$, refutation of the full odd system at reduced degree
at most $r$ is equivalent to refutation at that degree on every
block, assigning an arbitrary odd total to each block. A bridge counts as a two-vertex block.
\end{corollary}
\begin{proof}
The tree test is independent of the position of the odd charge.
Place the entire charge at a vertex in the block being tested.
Set the signs off the block to $1$. Restriction cannot increase
degree, exterior equations become identities and the remaining
equations are precisely those of the block. Use the equivalent
star binomials for this substitution.

Conversely root the block incidence tree at one block. In a
descendant block, once its descendants have been processed, all
local stars except possibly the parent articulation are known.
Use recovery there to obtain the local star whose charge is
the sum from the other vertices. Cancel it from the full
articulation star by toggles inside that star and concatenation.
For several child blocks at the same vertex repeat the cancellation.
Each step transfers the sum of the removed charges to the remaining
star and preserves the total parity. The root block is left with
odd total charge and can be refuted.
\end{proof}

\subsection{A sharp restriction on prescribed splits}

For complete tables the condition $r\ge\Delta$ accounts for the
degrees of the input words. With a single balanced binomial per
vertex, the weaker condition $\Delta<2r$ in
Proposition~\ref{prop:main} has a different role. At equality the
placement of the inputs can carry information that the graph loses.

\begin{proposition}[Dependence on the input split]\label{prop:split}
For every $r\ge2$, let $G=K_{2,2r}$ with the charge one at one
of its two degree-$2r$ vertices and zero elsewhere. Then
$\cw(G)=2r$. In the balanced binomial encoding the minimum
reduced refutation degree is $r$ if the two high-degree vertices
use the same unordered partition of their common neighbors,
and $r+1$ otherwise.
\end{proposition}
\begin{proof}
Write the two vertices as $u,v$ and list the other vertices
between them in any order. Each proper nonempty prefix has
cut size $2r$. A caterpillar displaying these prefix cuts and
singletons attains the lower bound from the leaf $u$.

Let $s_i,t_i$ be the signs on the two edges of the path
$u,i,v$ and use subscripts on products as for $y_A$. The internal
relations are $s_i=t_i$. On the two stars the relations are
\[
                s_A=-s_{A^c},\qquad t_B=t_{B^c},
                \qquad |A|=|B|=r ,
\]
with complements in the set of $2r$ common neighbors.
If the partitions agree, replace the $t_i$ by $s_i$ one at a
time, multiplying the corresponding equality by the other $r-1$
factors. We get $2s_A=0$, from which we can derive $1$ at degree
$r$. Both star inputs have degree $r$, and removing either one
leaves a satisfiable system.

Otherwise substitute $s_i=t_i=z_i$ in the sign quotient. Substitution
commutes with multiplication and never increases reduced degree.
The four sets $A,A^c,B,B^c$ are distinct. In the span of
$z_A+z_{A^c}$ and $z_B-z_{B^c}$, every nonzero vector has at
least one whole complementary pair in its support. Multiplication
by any $z_i$ sends one member of that pair to degree $r+1$.
No cancellation is possible since this multiplication permutes the
basis. The span is therefore closed under every permitted product
at degree $r$ and excludes $1$. Finally at degree $r+1$ the star at $u$ has size
$2r<2(r+1)$. Lemma~\ref{lem:loose} moves its split to the
one specified at $v$, reducing to the first case.
\end{proof}

For example on $K_{2,4}$ the splits $12\mid34$ and $13\mid24$
require degree three together. Choosing $12\mid34$ at both
vertices lowers the degree to two. With complete tables the same
graph requires degree four by Corollary~\ref{cor:degree}.

\section{Which cubic graphs pass at degree three?}\label{sec:cubic}

For $m\ge7$ let $H_m$ be the bipartite graph on two copies of
$\mathbb Z_m$ in which
\[
                   L_i\ \text{is joined to}\ R_i,R_{i+1},R_{i+3}.
\]
These are the Levi graphs of the cyclic configurations with base
line $\{0,1,3\}$ \cite{ALS}. In particular $H_7$ is the Heawood
graph. We characterize these graphs by a proof property.

\begin{theorem}\label{thm:cubic}
Let $G$ be a connected simple cubic graph on $2m\ge14$ vertices
in which
\begin{equation}\label{eq:small}
 f(S)<6\quad\Longrightarrow\quad
                \min\{|S|,|V\setminus S|\}\le3 .
\end{equation}
The odd vertex tables have a reduced degree-three refutation if and
only if $G$ is isomorphic to $H_m$. Every $H_m$ satisfies
\eqref{eq:small} and has carving width six.
\end{theorem}

\begin{proof}
A tree with unit weight on each leaf has a node at which each
branch has at most half the total weight. To find one, move into
a branch containing more than half as long as possible. No move
can be reversed. For a tree passing the criterion at $r=3$, each
branch here has at most three leaves by \eqref{eq:small}. There
are at least five branches. By \eqref{eq:interval} each has even
boundary and hence even size, since $G$ is cubic. Thus every
branch consists of two vertices. They must be adjacent to have
cut size below six.

Contract these pairs. Each $f_i=4$, so $c_i=1$ in the proof of
Proposition~\ref{prop:numeric}. There is one edge between pairs
at cyclic distance one or two and no other interpair edge.
The contracted graph is the square of a cycle of length $m$.

We next determine the endpoints before contraction. Condition
\eqref{eq:small} forbids cycles of length four and five, since
their vertices would have cut size at most the cycle length.
A triangle together with one outside neighbor is forbidden for
the same reason. Thus the girth is at least six. Every triangle
on three consecutive pairs lifts to a cycle of length at most six.
To have length six the two incident edges at each pair must meet
different endpoints. At pair $i$ the outgoing edges to the pairs
\[
                      i-2,\quad i-1,\quad i+1,\quad i+2
\]
therefore alternate between its two vertices. Call the second
endpoint $L_i$ and the first $R'_i$. Then $L_i$ is adjacent to
$R'_i,R'_{i-1},R'_{i+2}$. Putting $R'_i=R_{i+1}$ gives exactly
the stated pattern.

Conversely, in $H_m$ pair $L_i$ with $R_{i+1}$. The remaining
edges have offsets $-1$ and $2$ between pairs. At a central node
use the pairs in cyclic order, with a trivalent node joining each
pair of leaves to the center. Each pair has cut size four. In
the square of the cycle, an interval with at least two pairs on
each side has two crossing edges of length one and four of length
two. This proves \eqref{eq:interval}, and refining the tree gives
$\cw(H_m)\le6$.

It remains to check the small cuts. More generally every connected
simple vertex-transitive cubic graph of girth at least six satisfies
\eqref{eq:small}, as also follows from the cyclic connectivity
theorem of Nedela and \v Skoviera~\cite[Theorem~17]{NS}. Here is
a direct argument. If the condition fails, among cuts with both
shores of size at least four minimize the order, then take a
smallest shore $S$ at this order. Its size is at most half the
order of the graph and at least seven. Indeed four or five
vertices induce a forest and six induce at most a single cycle
with no chord, or a forest.

If a distinct automorphic image $T$ overlaps $S$ in four or more
vertices, the complement of their union also has at least four
vertices. Submodularity gives
\[
          f(S\cap T)+f(S\cup T)\le f(S)+f(T).
\]
Both terms on the left must be minimal, contradicting the choice
of $S$. For an overlap of one to three vertices apply the same
argument to the two differences, each of size at least four.
Thus the images partition the vertices. Transitivity now gives
every vertex the same positive number of neighbors outside its
part. This forces $f(S)\ge|S|\ge7$.

Translations and the swap $L_i\leftrightarrow R_{-i}$ act
transitively on $H_m$. Its offsets have six distinct nonzero
ordered differences, ruling out four-cycles, and the edges of
offsets zero and one connect the graph. Hence \eqref{eq:small}
holds. A subcubic tree of width below six would have at most
three branches at its weight center, each with at most three
leaves. This proves the lower bound six.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.94,every node/.style={font=\small}]
\foreach \i in {0,...,6}{
 \coordinate (x\i) at (90-360*\i/7:1.9);
}
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,7))},
             evaluate=\i as \k using {int(mod(\i+2,7))}] in {0,...,6}{
 \draw[thick] (x\i)--(x\j);
 \draw[highlight] (x\i)--(x\k);
}
\foreach \i in {0,...,6}{
  \node[circle,draw,fill=white,inner sep=2pt] at (x\i) {$P_{\i}$};
}
\begin{scope}[shift={(4.35cm,0cm)}]
\foreach \i in {0,1,2}{
  \coordinate (l\i) at (2.25*\i,1.05);
  \coordinate (r\i) at (2.25*\i,-1.05);
  \draw[thick] (l\i)--(r\i);
  \node[above=3pt] at (l\i) {$L_{\i}$};
  \node[below=3pt] at (r\i) {$R'_{\i}$};
}
\draw[highlight,line width=1.3pt] (r0)--(l1) (r1)--(l2) (l0)--(r2);
\foreach \i in {0,1,2}{
  \fill (l\i) circle (2.4pt);
  \fill (r\i) circle (2.4pt);
}
\end{scope}
\end{tikzpicture}
\caption{Left, the pairs of the Heawood graph after contraction.
Right, the triangle on $P_0,P_1,P_2$ lifts to a six-cycle. The
three vertical edges are the contracted pairs. Crossings without
dots are not vertices.}
\label{fig:lift}
\end{figure}

\subsection{Opposite answers at the same order and width}

The Pappus graph $P$ has a cycle on $0,\ldots,17$ with a matching
from $i$ to $i+s_{i\bmod 6}$ modulo $18$, where
$s=(5,7,-7,7,-7,-5)$ \cite{Pappus}. It is cubic and bipartite.
For clarity the neighbors of the even vertices are
\[
\begin{array}{c|rrrrrrrrr}
i&0&2&4&6&8&10&12&14&16\\ \hline
 &1&1&3&5&1&3&11&7&9\\
 &5&3&5&7&7&9&13&13&15\\
 &17&13&15&11&9&11&17&15&17
\end{array}
\]
No two columns share two entries. Here is a short verification
of \eqref{eq:small}. Take $4\le |S|\le9$, with $a\le b$ vertices
of the two colors, and let $t$ be the number of induced edges.
For the induced degrees $d_j$ on the side of size $b$,
\[
         \sum_{j=1}^{b}\binom{d_j}{2}\le\binom{a}{2}.
\]
If $a=0$, the cut has size $3b\ge12$. For $1\le a\le2$, the inequality $\binom{d}{2}\ge d-1$ gives
$t\le b+\binom{a}{2}$ and $3(a+b)-2t\ge6$. For $a=3,4$
use $\binom{d}{2}\ge2d-3$ to get
$3(a+b)-2t\ge3a-\binom a2=6$.

Join two even vertices if they have \emph{no} common neighbor.
The table gives three triangles, on $\{0,10,14\}$, $\{2,6,16\}$
and $\{4,8,12\}$. On either color of $H_9$ this rule gives
differences $\pm4$ in $\mathbb Z_9$, hence one nine-cycle.
The connected bipartite graphs are therefore nonisomorphic.
Theorem~\ref{thm:cubic} rules out degree three for $P$.
Its carving width is at least six by the center argument.
For the reverse bound split the cycle into three successive
groups of six starting at zero. Each induces a six-cycle.
At a central trivalent node use these groups, then split each
into two three-vertex paths and split each path into an edge
and a singleton. All displayed cuts have size at most six.

\begin{table}[H]
\centering
\begin{tabular}{lccccc}
\toprule
Graph & Vertices & $\Delta$ & $\cw$ & Reduced degree & Recoverable at $r=3$\\
\midrule
Heawood $H_7$ &14&3&6&3& $14/14$\\
$H_9$ &18&3&6&3& $18/18$\\
Pappus $P$ &18&3&6&4& $0/18$\\
\bottomrule
\end{tabular}
\caption{Complete tables over any field of characteristic different
from two. The last column counts omissions for which the consistent
completion is derivable.}
\label{tab:examples}
\end{table}

The two graphs on eighteen vertices distinguish the endpoints
even with the number of variables fixed. The family $H_m$ also
shows that the valencies needed in Definition~\ref{def:cut}
are unbounded at fixed $r$. Every successful tree for $H_m$ at
$r=3$ has a node with $m$ branches by the center argument.

\section{Multiplication by assignment words}\label{sec:words}

Consider a different convention. Instead of multiplying a reduced
line by one sign, one may multiply a line by an entire assignment
indicator and test the result only after cancellation. We show
that this rule on formal literals gives exactly the same test for
complete parity tables.

For a finite set of bits use the algebra
\[
 R_K=K[x_i,\bar x_i:i\text{ a bit}]/
          (x_i^2-x_i,\ \bar x_i^2-\bar x_i,\ x_i\bar x_i:i\text{ a bit}).
\]
A \emph{word} specifies a partial assignment by taking $x_i$ for a
one and $\bar x_i$ for a zero. Words form a basis, since on each
bit $1,x_i,\bar x_i$ are independent by evaluation at
$(0,0),(1,0),(0,1)$. Products merge compatible assignments and
vanish on a conflict. The complement $x_i+\bar x_i-1$ is a premise,
separate from the algebraic reduction.

Let $\cD_r$ consist of all words on at most $r$ bits, including
$1$. Take the least subspace $U$ of their span that contains the
complement premises and the violating words of the supplied tables
and satisfies
\begin{equation}\label{eq:word}
 g\in U,\quad h\in\cD_r,\quad hg\in\operatorname{span}\cD_r
                    \quad\Longrightarrow\quad hg\in U .
\end{equation}
An individual term of the product can exceed the bound if its
coefficient cancels in the sum. Let $\pi$ denote evaluation on the
Boolean cube, with $y_i=\bar x_i-x_i$ there.

\begin{theorem}\label{thm:word}
For arbitrary complete parity tables of arity at most $r$, $U$ is
the inverse image in $\operatorname{span}\cD_r$ of their reduced
degree-$r$ space. A word belongs to $U$ exactly when it violates a
derived parity equation on a subset of its support, with the
impossible empty equation allowed. Consequently exchanging derived
words among fields of characteristic different from two does not
enlarge any of the spaces.
\end{theorem}
\begin{proof}
\emph{The Boolean kernel and the easy inclusion.}
On a word we can replace $\bar x_i$ by $1-x_i$ at the cost of a
complement premise times a word on the other bits. All these
products fit. The remaining multilinear $x$-monomials are
independent on the cube, so $U$ contains the kernel of $\pi$
on the short space. It also realizes the signed rules.
Represent $y_A$ by $\prod_{i\in A}(\bar x_i-x_i)$ and use the
kernel for initial changes of basis. For a legal toggle, both
literal products separately fit on both endpoints. Their
difference realizes the sign multiplication modulo the kernel.
A negative loop gives $1$ by removing the bits of its index and
then all words by \eqref{eq:word}. We can thus assume there is
no negative loop. Write $\cW$ for the signed-difference span of
Lemma~\ref{lem:signed}. We have proved $\pi^{-1}(\cW)\subseteq U$,
where the inverse image is restricted to the short space.

\medskip
\noindent\emph{Restriction and cancellation.}
It remains to show that this inverse image is closed under
\eqref{eq:word}. Suppose $\pi(g)\in\cW$ and $h$ fixes the assignment
$b$ on $I$. Restrict $\pi(g)$ to $b$ and write the result in the
outside characters $y_M$, $M\cap I=\emp$. Call $M$ low if
$|M|\le r-|I|$. Only low terms can have nonzero coefficients if
$hg$ fits. Indeed $\pi(h)=p_b$ has nonzero coefficient
$2^{-|I|}y_I(b)$ at $I$. In $p_b\pi(g)|_b$ each outside coefficient
contributes to its own distinct term $y_{M\cup I}$.

Project every signed edge of the closure by deleting internal
bits in $I$ and evaluating their signs at $b$. The restricted
polynomial is in the span of these projected edge differences.
Any vector in this span supported on low vertices is a combination
of signed path differences between low vertices, allowing negative
walks based at one low vertex. Indeed in each component with a
low vertex, choose such a vertex as base and eliminate other low
coordinates along paths to it. Consistency makes the remaining
coefficient zero. In an inconsistent component a negative walk
at the base supplies twice its coordinate. Components containing
no low vertex give zero.

\medskip
\noindent\emph{Lifting paths with large intermediate indices.}
Follow one projected path from a low index $L$. Keep the original
edges that projected to it. At a current outside vertex $M$ let $C$
be the symmetric difference of all internal changes so far and let
$\sigma$ be the product of the \emph{original} signs. We claim
\begin{equation}\label{eq:lift}
 L\cup(Z\sd C)\rel{\sigma} M\cup Z
            \qquad(Z\subseteq I,\quad |Z|+|M|\le r).
\end{equation}
Initially this is an identity. Suppose the next original edge has
internal parts $P,Q$ at its near and far ends. Use $Z=P$ and
concatenate. This gives the required relation at the far end
with internal part $Q$ and updated change $C\sd P\sd Q$.
Toggle from $Q$ to any feasible internal part by deleting first
and adding second. The right side fits throughout. The left side
fits because $L$ is low. This proves \eqref{eq:lift}.

At a low final vertex $N$ take $Z=\emp$. The projected path
difference is
$y_L-\sigma y_C(b)y_N$. Since $p_b y_C=y_C(b)p_b$, we have
\[
 p_b(y_L-\sigma y_C(b)y_N)
   = y_C(b)\,p_b(y_{L\cup C}-\sigma y_N).
\] Expand $p_b$ in characters on
$I$. Each resulting difference lies in $\cW$ by toggles, since
both outside ends are low. Summing over paths proves
$\pi(hg)\in\cW$ even when the unreduced list of terms uses larger
supports. Minimality gives the reverse inclusion.

\medskip
\noindent\emph{Individual words.}
For a word on $J$, let $H$ be the subsets of $J$ related to
$\emp$. Within $J$ all translations fit, so $H$ is a subgroup for
$\sd$, its signs $s_A$ form a character and the other classes
restricted to $J$ are cosets. The word of assignment $b$ evaluates to
\[
                    2^{-|J|}\sum_{A\subseteq J} y_A(b)y_A .
\]
Identify the coordinates of the coset of $D$ with $y_D$ using
the signed relations. Its coefficient becomes
\[
                2^{-|J|}y_D(b)\sum_{A\in H}y_A(b)s_A .
\]
This is zero on every coset if some sign is violated, by pairing
terms. Otherwise the sum is $|H|$, a power of two, hence nonzero.
Different cosets give independent coordinates in the quotient.
If a negative loop exists the empty equation with sign $-1$
is derivable. This proves the word test in all cases. Its answer
does not depend on the field, so transmitting any such word adds
a line already present in the receiving space.
\end{proof}

In particular Theorem~\ref{thm:main} holds without modification
for the word rule, including any number of rounds of exchange of
derived words. The proof used the availability of every short
word and of every violating assignment in each supplied table.

\begin{corollary}\label{cor:synch}
For any nonempty finite list of finite fields of odd characteristic,
the synchronized algebraic width of the odd Tseitin CNF on the
edge bits, with baseline $\Delta$, equals the minimum reduced
degree in Corollary~\ref{cor:degree}.
\end{corollary}
\begin{proof}
In the synchronized closure of \cite{LiW}, each field operates on
Boolean functions, multiplying by a single value indicator when the
product fits, and fields exchange excluded tuples. The degree spaces
in the indicator and character bases agree. For a line $g$ of degree
at most $r$, the product $(1\pm y_i)g/2$ fits if and only if $y_i g$
fits, by linearity. Hence the individual closures are the reduced
spaces. The word test in Theorem~\ref{thm:word} makes every
transmission redundant.
\end{proof}

\section{Counting degree before reduction}\label{sec:formal}

We finish with a distinction that affects the answer even on
the graphs in Table~\ref{tab:examples}. In ordinary polynomial
calculus count total degree in the polynomial ring. Use the
indicators $p_b$ and the equations $y_e^2-1$, with multiplication
by one variable. Equivalently for our bounds one may use the
one-bit Boolean clause encoding, with Boolean axioms and optional
twin variables as in PCR \cite{ABRW}. In the latter case the
premises are the violating words, $x_i^2-x_i$, the corresponding
axioms for twins, and $x_i+\bar x_i-1$. With no twins use
$1-x_i$ in place of $\bar x_i$. The degree limit applies also
to a product before the Boolean equations are used.

\subsection{A strict carving-width bound}

\begin{theorem}\label{thm:formal}
Let $D$ be the reduced refutation degree for complete vertex tables
of odd total charge. In any of the formal encodings just described,
let $d$ be either the minimum refutation degree or the minimum
degree to recover the consistent table at any one specified vertex.
Then
\[
        \max\{D,\lfloor\cw(G)/2\rfloor+1\}\le d\le D+1 .
\]
In particular, if $\cw(G)=2r$ and the tables admit a reduced
degree-$r$ refutation, every one of these formal degrees is $r+1$.
\end{theorem}
\begin{proof}
Evaluation in the sign quotient takes a formal derivation of degree
$d$ to a reduced derivation of degree at most $d$. Multiplication
by a Boolean literal is multiplication by $(1\pm y_e)/2$, and
the line before multiplication has degree at most $d-1$ unless
it is zero. The lower bound $D$ follows from Corollary~\ref{cor:degree}.
Also a formal recovery of degree $d$ gives a refutation of degree
$d$ by reinstating the opposite table and summing all indicators
on that star. With twins, replace the complementary literals by
$1-x_i$ using complement multiples on the same support.

For the upper bound simulate the signed derivations of
Proposition~\ref{prop:main}. A toggle requires degree at most
$D+1$, since a repeated factor is removed by a multiple of
$y_e^2-1$ of at most that degree. In Boolean variables substitute
$y_e=1-2x_e$ and use $y_e^2-1=4(x_e^2-x_e)$. Initial and target
changes of basis on a star are multilinear identities there.
With twins use the same complement substitutions in either
direction. This also gives the upper bound for recovery.

The one-degree simulation for reduced sign proofs also appears
in \cite{PS}. We now strengthen the lower bound at even width.

We prove the strict inequality $\cw(G)<2d$ for any such formal
refutation. Suppose instead that $\cw(G)\ge2d$. Since $d\ge\Delta$,
all singletons are loose at threshold $2d$. Apply the trivalent
version of the orientation argument in Remark~\ref{rem:trivalent},
using the absence of a carving of width below $2d$. On indices
of size at most $d$ join all pairs whose difference is a loose
cut, labelling each edge by its small shore $X$ with sign
$(-1)^{a(X)}$. Let $N$ be the span of the signed edge differences.

Call an index low if its size is at most $d-1$. A walk starting
at a low index has every prefix difference of size at most
$2d-1$. It is a cut. Its small shore is the symmetric difference
of the labels along the prefix, by induction using
Remark~\ref{rem:trivalent}. In particular every component with
a low index has consistent signs, since every closed walk based
there is positive. Thus $1\notin N$.

All evaluated premises belong to $N$ by the star change of basis.
If an element of $N$ has degree at most $d-1$, the component
argument of Lemma~\ref{lem:signed} writes it as a combination
of path differences between low indices. Each has a direct edge
of the same sign by the prefix property. Toggling its ends gives
another edge in the graph, since the difference is unchanged
and both new ends fit. Consequently $N$ contains the evaluations
of every formal line by induction, even for multiplication by
$(1\pm y_e)/2$. This contradicts $1\notin N$.
\end{proof}

\subsection{Which negative loops certify a formal refutation?}

There is a direct way to check the difference between the two
degree conventions. Fix a formal bound $d\ge\Delta$. Call an
index \emph{low} here if its size is less than $d$. Start with
the star splits on indices of size at most $d$. Close under signed
paths as in Section~\ref{sec:signed}, but allow a toggle only on
a pair of low endpoints. Internal indices on the path may have size
$d$. Write $\Gamma_d$ for the resulting signed graph.

\Needspace{8\baselineskip}
\begin{lemma}[Formal test]\label{lem:ftest}
With complete tables, each of the formal encodings above admits
a degree-at-most-$d$ refutation exactly when a component of
$\Gamma_d$ contains both a low index and a negative closed walk.
For satisfiable premises a complete target table of arity at most
$d$ is derivable
at this bound exactly when all its signed splits occur in
$\Gamma_d$.
\end{lemma}
\begin{proof}
All path differences are derivable as multilinear representatives.
Indeed concatenate by linear combination, and multiply a difference
between low endpoints at cost at most $d$, including the reduction
of a repeated factor as in Theorem~\ref{thm:formal}. The same
substitutions as there handle Boolean variables and twins.
A negative walk in a component containing a low index can be
transported to that index by a path and its reverse. Divide by two
and remove the factors of the resulting monomial within degree $d$.

Suppose there is no such component. Let $M$ be the span of
the edge differences of $\Gamma_d$ in the sign quotient. A
component with inconsistent signs spans its entire coordinate
space, since a negative loop gives twice its monomial. By assumption
every such component contains only degree-$d$ indices. Thus
$1\notin M$, and every element of $M$ of degree less than $d$ is
a combination of path differences on low endpoints by
the component argument of Lemma~\ref{lem:signed}. These differences
can all be toggled. Induction on formal lines, evaluated in the
quotient, proves containment in $M$. This also proves the target
test, since satisfiability rules out every negative walk, and the
star indicators and the signed splits span the same space.
\end{proof}

For fixed $d$, saturating the signed pairs takes polynomial
time in the number of indices, hence $(2+|V|+|E|)^{O(d)}$ time.
A negative walk confined to a component of degree-$d$ monomials
alone does not license the first multiplication that would
remove a factor. With the reduced convention that multiplication
is legal.

\subsection{A degree-four proof on the Pappus graph}

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:formal-pappus}
The formal degree for each graph of Table~\ref{tab:examples}
is four, both for refutation and for recovery at any vertex.
\end{proposition}
\begin{proof}
For $H_m$ this follows from Theorem~\ref{thm:formal}. For the
Pappus graph the reduced lower bound is four. We describe a
formal degree-four proof. In what follows all relations carry
the sign of the sum of the charges they represent. We omit
these signs in the displays.

Use the three groups of six vertices from Section~\ref{sec:cubic}.
At each group its edges to the two other groups form two triples
$U,W$ alternating along its six-cycle, by the matching formula.
Split the six-cycle into two consecutive three-vertex paths $F,F'$.
Write $B$ for the two edges between the paths. Interchange $U,W$
if necessary so that $F$ meets two edges of $U$ and one edge
$w$ of $W$, while $F'$ meets one edge $u$ of $U$.

On either path all splits of its five-edge boundary into two
and three edges are available in formal degree four. Indeed,
discard edges entirely outside the path and identify all exterior
vertices to a single vertex. The four-leaf tree grouping two
adjacent path vertices has leaf orders $3,3,3,5$ and internal
order four. The tree direction of Proposition~\ref{prop:main}
at $r=3$ derives the exterior split from the three stars. It
also works in reverse, using any given exterior split and the
other two stars to recover a missing star. Every toggle in these
calculations has formal degree at most four by the simulation
above.

The two paths supply
\[
 U\setminus\{u\}\sim B\cup\{w\},\qquad
 W\setminus\{w\}\sim B\cup\{u\}.
\]
Multiplying by $y_u,y_w$, respectively, gives
$U\sim B\cup\{u,w\}\sim W$. Concatenate before any further
multiplication. The three groups now give a closed chain on
triples with sign $-1$. Its starting monomial vanishes, and
multiplying away its three factors gives a refutation.

For recovery first call the path containing the omission $F$,
then choose $U,W$ according to the same rule. The two other groups together supply $U\sim W$.
Multiply by $y_u$ to obtain
$U\setminus\{u\}\sim W\cup\{u\}$.
From $F'$ use the split $(W\setminus\{w\})\cup\{u\}\sim B$ and
multiply by $y_w$. It gives $W\cup\{u\}\sim B\cup\{w\}$.
Concatenation yields precisely the split for the exterior of
$F$, with sign given by the total charge outside $F$.
The reverse path computation recovers the required star, and
its splits give the full table. Every sign multiplication in this construction begins with
degree at most three.
\end{proof}

Thus the two eighteen-vertex graphs have different reduced
degrees and equal formal degrees. The use of a degree-four
monomial as an intermediate term in a linear combination does
not require permission to multiply that monomial again.

\subsection{Formal recovery can depend on the omitted vertex}
\label{sec:seven}

We now return to the question in the introduction. Even with
complete tables, the equality of refutation degree and all recovery
degrees can fail when the degree is counted before reduction.

\begin{theorem}\label{thm:seven}
Let $G$ be obtained from $K_{3,4}$ on the parts $\{a,b,c\}$ and
$\{p,q,s,t\}$ by adding $pq$ and $st$. Give $G$ any odd total
charge. The reduced refutation and recovery degrees all equal four.
In each of the formal encodings the refutation degree is four, but
the recovery degree is
\[
 \begin{cases}
       4 &\text{at } a,b,c,\\
       5 &\text{at } p,q,s,t .
 \end{cases}
\]
\end{theorem}

\begin{figure}[H]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\foreach \x/\lab in {0.9/a,2.7/b,4.5/c}{
  \coordinate (v\lab) at (\x,1.25);
}
\foreach \x/\lab in {0/p,1.8/q,3.6/s,5.4/t}{
  \coordinate (v\lab) at (\x,-.90);
}
\foreach \u in {a,b,c}{
  \foreach \v in {p,q,s,t}{
    \draw[black!64,semithick] (v\u)--(v\v);
  }
}
\draw[highlight,line width=1.2pt] (vp) to[bend right=32] (vq)
                                   (vs) to[bend right=32] (vt);
\foreach \v in {a,b,c}{
 \node[circle,draw,fill=white,inner sep=2.5pt] at (v\v) {$\v$};
}
\foreach \v in {p,q,s,t}{
 \node[circle,draw=highlight,fill=white,text=highlight,inner sep=2.5pt] at (v\v) {$\v$};
}
\node[anchor=west,align=left,text width=7.0cm] at (6.9,0) {
 \textbf{Which star is missing?}\\[5pt]
 Upper row:\quad formal degree $4$.\\
 Lower row:\quad formal degree $5$.\\[5pt]
 The extra edges $pq$ and $st$ are shown
 below the complete bipartite graph.
 Every vertex has degree four.};
\end{tikzpicture}
\caption{The graph in Theorem~\ref{thm:seven}. All seven vertices
have recovery degree four after reduction. The two values in the
diagram count products before reduction.}
\label{fig:seven}
\end{figure}

\begin{proof}
All vertices have degree four. Any cut with at least two vertices
on each side has order at least six. Indeed the smaller shore has
size two or three, inducing at most one or three edges, respectively.
There is a carving of width six with three central branches on
$\{a,p,q\},\{b,s,t\},\{c\}$, splitting each triangle into a pair
and a singleton. Every trivalent carving has an internal edge, so
$\cw(G)=6$. Corollary~\ref{cor:degree} gives the reduced degrees.
Theorem~\ref{thm:formal} leaves the formal possibilities four and five.

\medskip
\noindent\emph{Recovering at $c$.}
In the following displays a label over a step specifies the star
whose sign it carries. Write $ap$ for the edge joining $a$ to $p$,
and similarly for other edges. Use
\[
 \{as,at,bq\}
 \xrightarrow{a}\{ap,aq,bq\}
 \xrightarrow{q}\{ap,cq,pq\}
 \xrightarrow{p}\{bp,cp,cq\}.
\]
Each step takes a two-against-two split of its star and multiplies
both terms by one common sign. Eliminate the intermediate terms
and multiply by $y_{bp}$. At formal degree four this gives
\[
 X=\{as,at,bp,bq\}\ \sim\ \{cp,cq\}
\]
with the product of signs at $a,q,p$. Swapping $a,b$ and exchanging
$p,q$ with $s,t$, respectively, preserves $X$ and gives
$X\sim\{cs,ct\}$ with the product of signs at $b,t,s$. Hence the split
$\{cp,cq\}\sim\{cs,ct\}$ has the consistent completion sign at $c$.
From this split Lemma~\ref{lem:loose} at radius three gives all
splits with both sides of size at most three. One more toggle
from a one-against-three split yields the empty-against-four
split. Every multiplication starts at degree at most three.
This gives the complete table and hence a refutation at degree
four on restoring the original star. Symmetry gives the other
two recoveries in the first part, for arbitrary charges.

\medskip
\newpage
\noindent\emph{The obstruction at $p$.}
Omit $p$ and use the formal test of Lemma~\ref{lem:ftest} with
$d=4$. We can ignore signs for the following nonconnection
argument. Every related pair differs by a cut, since the initial
differences are stars, concatenation adds cuts and toggling preserves
differences. All cuts are even. Thus paths join indices of the same
parity. Odd indices have size one or three. Low even indices have
size zero or two.

Suppose a relation between low even indices of difference $J_p$
appears for the first time, constructing the closure one rule at
a time. Before that step every difference between related low
even indices is empty or a supplied star. Indeed it has size at
most four and every nonempty cut of size at most four is a star.
It follows that each odd relation available before that step is a
path of odd indices with successive differences equal to supplied
stars. This is true initially and survives concatenation. A toggle
producing an odd relation must start at two low even indices, so
it merely inserts one such step or an identity.

Consequently every even relation up to and including the first
one in question is built by concatenating initial even star steps
and translates of these odd paths by a single edge. Each translate
uses the same edge throughout that path. The desired endpoints
must split $J_p$ into two pairs. One pair avoids $pq$. By permuting
$a,b,c$ take this pair to be $L=\{ap,bp\}$, leaving $\{cp,pq\}$
as the other end.

We show that no allowed path of this form from $L$ leaves
\[
 \mathcal A=\{L,H_a,H_b\},\qquad
 H_a=\{aq,as,at,bp\},\qquad H_b=\{ap,bq,bs,bt\}.
\]
Consider any even step whose difference is a supplied star. From
$L$ the star must meet $L$, so it can only be $a$ or $b$. These
lead to $H_a$ and $H_b$. From a four-set the star must meet it
in at least two edges. Only $a$ does so at $H_a$, and only $b$
at $H_b$, returning to $L$.

Finally, translating an entire odd path by one fixed edge
gives an even path of the same star differences. All its
intermediate vertices fit because the original odd indices
have size at most three. Hence this translated path cannot
leave $\mathcal A$ either.

Since $\{cp,pq\}\notin\mathcal A$, the alleged first relation
cannot appear. In particular the complete target table cannot
be recovered at degree four. The upper bound five follows from
Theorem~\ref{thm:formal}. The four vertices in the second part
are interchangeable by graph automorphisms, and the obstruction
did not use the choice of charges.
\end{proof}

The formal recovery degrees in Theorem~\ref{thm:seven} differ by
the largest amount allowed by Theorem~\ref{thm:formal}. For reduced
degree, the ability to place a relation on any fitting pair at a
loose cut is what allows a single tree to serve every root.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\phantomsection\end{document}